\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\RequirePackage{amssymb,amsmath,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\usepackage{tikz}
\title[Projectively Unique Polytopes]{Infinitely Many Projectively Unique Polytopes in Every Dimension at Least Four}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{pvx6961@autuni.ac.nz}
\date{28 December 2026}
\thanks{ORCID: \href{https://orcid.org/0009-0004-8313-9696}{0009-0004-8313-9696}. Licensed under CC BY 4.0.}
\hypersetup{pdftitle={Infinitely Many Projectively Unique Polytopes in Every Dimension at Least Four},pdfauthor={Aran S. Ziegler},pdfsubject={Projective uniqueness and realisation spaces}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\calS}{\mathcal S}
\newcommand{\calA}{\mathcal A}

\begin{document}
\begin{abstract}
We prove that in each fixed dimension at least four there are infinitely
many combinatorial types of projectively unique polytopes. This answers
the finiteness question of Perles and Shephard in the remaining dimensions
four through sixty-eight. For every positive integer \(k\) we construct
a rational four-polytope with \(1836k-6\) vertices. A separate example
with 394 vertices disproves the McMullen--Shephard conjecture that
eleven types exhaust dimension four. We select points on a product of
two parabolas. Incidences on pairs of rectangles force a common
recurrence along each axis. Two further supporting hyperplanes measure
steps of different lengths against the same linear functional and
determine the recurrence. The proofs of projective uniqueness for the
394-vertex example and the infinite family, including the passage to
higher dimensions, have been fully formalised in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}

A polytope is \emph{projectively unique} if every polytope with the same
face lattice is its image under a projective transformation defined on
the whole polytope. Thus the incidences alone determine the geometry
up to a change of projective coordinates. How many distinct face
lattices can have this property in a fixed dimension?

Perles and Shephard asked this finiteness question in the 1960s, as
recorded by Adiprasito and Ziegler \cite[pp.~1--2, Problem P-S]{AZ}.
The constructions of Perles and Shephard in 1974 \cite{PS} and McMullen
in 1976 \cite{McM} produced examples with many vertices as the dimension
increases. In dimension four there was a more precise prediction.
Shephard's list consists of eleven types, with vertex counts
\[
  5,\ 6,\ 6,\ 7,\ 6,\ 8,\ 6,\ 9,\ 7,\ 8,\ 7.
\]
The McMullen--Shephard conjecture asserts that this list is complete
\cite[Conjecture M-S and Appendix~A.3, Table~A.1]{AZ}.

In 2015 Adiprasito and Ziegler \cite[Theorems~I and~II]{AZ} constructed
arbitrarily large four-polytopes with realisation spaces of bounded
dimension and obtained infinitely many projectively unique types in
each dimension \(d\ge69\). The range \(4\le d\le68\) is singled out in
the 2020 preprint of Bogart, Gouveia and Torres \cite[p.~2]{BGT}.
Our construction obtains projective uniqueness already in dimension four.

\begin{theorem}\label{thm:family}
For every integer \(k\ge1\) there is a rational projectively unique
four-polytope with \(1836k-6\) vertices. For every \(d\ge4\) there are
infinitely many pairwise combinatorially distinct projectively unique
\(d\)-polytopes. They can be taken to have \(1836k-6+(d-4)\) vertices.
\end{theorem}

The first assertion gives an unbounded sequence at a single fixed
dimension. Each pyramid adds one dimension and one vertex, so the
second assertion answers the remaining cases of Problem P-S. The
sequence begins at 1830 vertices in dimension four. We also give a
smaller construction.

\begin{theorem}\label{thm:small}
There is a rational projectively unique four-polytope with 394 vertices.
A set of 165 distinct facets has exactly 2212 vertex--facet incidences.
The incidences and nonincidences on these facets suffice to determine
the polytope up to projective equivalence.
\end{theorem}

Already the vertex count in Theorem~\ref{thm:small} rules out all eleven
types in Table~A.1 of \cite{AZ}. We count just the selected facets.
Other facets need never be enumerated.

\subsection*{Method}
We use a height coordinate whose zero set contains four vertices.
In the chart of height one, two families of supporting hyperplanes
separate the other vertices into rows and columns. Each vertex acquires
coordinates \((p_i,q_j)\) in two planes, although most index pairs
\((i,j)\) are missing. One further hyperplane can compare two chords
of the first sequence and two chords of the second. The resulting
parallelisms force the step vectors along each sequence to satisfy a
constant recurrence. The essential point is how to determine that
constant. We compare a run of three steps with a run taken backwards
at twice the spacing. The same three indices in the other plane give
both runs a common scale.

\subsection*{Formal verification}
Lean~4 checks the two concrete constructions, the real reconstruction
from a face-lattice isomorphism, and the infinite sequence of distinct
face lattices after taking pyramids. Section~\ref{sec:verification}
describes the exact statements and the separate finite computation.

\section{A grid and its supporting hyperplanes}\label{sec:grid}

We specify conditions on a finite set of sites under which reconstruction
will work. Sections~\ref{sec:uniform} and~\ref{sec:small} supply two
ways to meet the conditions.

\subsection{A bounded affine section}
Fix an integer \(n\ge40\). In homogeneous coordinates
\((r,x,x',y,y')\) in \(\R^5\) consider the vectors
\[
\begin{aligned}
 P_{ij}&=(1,i,i^2,j,j^2) &&(0\le i,j\le n),\\
 U_-&=(0,-1,1,0,0),& U_+&=(0,1,2n+1,0,0),\\
 V_-&=(0,0,0,-1,1),& V_+&=(0,0,0,1,2n+1).
\end{aligned}
\]
Indices are integers. We call the last four vectors the \emph{height-zero
rays}, identifying each vector with its positive ray when convenient.
The linear form
\[
 \ell_n=(n^2+1)r+x'+y'-n(x+y)
\]
takes value \(n+1\) on each of them. On \(P_{ij}\) it takes value
\[
 (i-n/2)^2+(j-n/2)^2+n^2/2+1.
\]
Thus every ray has a unique point in the affine hyperplane
\(\ell_n=1\). If \(\calS\subseteq\{0,\ldots,n\}^2\), let
\(P(n,\calS)\) be the convex hull in this hyperplane of the four
height-zero points and the points for \((i,j)\in\calS\).
All its generating points are rational. A rational affine coordinate
system on \(\ell_n=1\) identifies the hull with a rational polytope
in \(\R^4\).

\subsection{The axis forms}
We describe a linear form by its values on grid vectors. The polynomial
\(c+\alpha i+\beta i^2+\gamma j+\eta j^2\) stands for
\(cr+\alpha x+\beta x'+\gamma y+\eta y'\). We select \(F=r\) and
\begin{equation}\label{eq:axes}
 H_s=(i-s)(i-s-1),\qquad K_s=(j-s)(j-s-1)
 \qquad(-1\le s\le n).
\end{equation}
For example, \(H_{-1}=i(i+1)\). Each \(H_s\) vanishes on both \(V\)
rays and takes the values \(2(s+1)\) and \(2(n-s)\) on \(U_-\) and
\(U_+\), respectively. The \(K_s\) have the exchanged evaluations.

\subsection{Two rectangles per centre}
The mixed forms are
\begin{equation}\label{eq:test}
 D(a,b,A,B,L)=A(2i-a)^2+B(2j-b)^2-L,\qquad A,B>0 .
\end{equation}
Write \(u=2i-a\) and \(v=2j-b\). The values of \(D\) on the four
height-zero rays, in the order \(U_-,U_+,V_-,V_+\), are
\begin{equation}\label{eq:ideal}
 4A(1+a),\quad 4A(2n+1-a),\quad 4B(1+b),\quad 4B(2n+1-b).
\end{equation}
For every \(a\in\calA=\{3,\ldots,2n-3\}\) take one \emph{ordinary}
form with \(b=\pi(a)\), where \(\pi\) permutes \(\calA\).
For \(t\in\calA\) put
\[
 r_t=2-(t\bmod 2),\quad R_t=r_t+2,\quad
 \Delta_t=R_t^2-r_t^2=4(r_t+1).
\]
Use \(A=\Delta_b\), \(B=\Delta_a\) and
\(L=A r_a^2+B r_b^2+AB\). The zero equation becomes
\begin{equation}\label{eq:rect}
 \frac{u^2-r_a^2}{\Delta_a}+\frac{v^2-r_b^2}{\Delta_b}=1 .
\end{equation}
Its grid solutions are exactly the corners of two rectangles,
\[
 (\abs u,\abs v)=(r_a,R_b)\quad\text{or}\quad(R_a,r_b).
\]
Indeed, by parity each summand is either \(0\), \(1\), \(-1/3\)
(the zero offset at an even centre), or at least \(8/3\). The only
way to sum to one uses \(0\) and \(1\). The range of centres ensures
all corners lie in the grid, since an even centre lies between \(4\)
and \(2n-4\).

Three corners of each rectangle will suffice. Whichever corner is
omitted, a horizontal side and a vertical side remain. In particular
we can compare the two horizontal chords even if they lie on different
rows of the grid.

\subsection{Five further forms}
Put
\[
 e=(0,1,2,3),\quad f=(n,n-2,n-4,n-6),\quad g=(5,5,4,0).
\]
In Table~\ref{tab:special}, \((e,g)\) denotes the four sites obtained by
pairing entries in order, and \(e+8=(8,9,10,11)\). For the last row
let \(W\) consist of the sites with
\[
 (2n+1-2i,2n+1-2j)\in\{(3,11),(7,9),(9,7),(11,3)\}.
\]

\begin{table}[ht]
\caption{Parameters in \eqref{eq:test} and required contacts. The last
column lists all contacts at height zero.}\label{tab:special}
\centering
\begin{tabular}{c|rrrrr|cc}
 & \(a\) & \(b\) & \(A\) & \(B\) & \(L\) & Sites & Rays\\ \hline
 \(X_1\) & 1 & \(-1\) & 5 & 1 & 126 & \((e,g)\) & \(V_-\)\\
 \(X_2\) & \(2n-2\) & \(-1\) & 5 & 4 & 504 & \((f,g)\) & \(V_-\)\\
 \(Y_1\) & \(-1\) & 17 & 1 & 5 & 126 & \((g,e+8)\) & \(U_-\)\\
 \(Y_2\) & \(-1\) & \(2n-2\) & 4 & 5 & 504 & \((g,f)\) & \(U_-\)\\
 \(Z\) & \(2n+1\) & \(2n+1\) & 1 & 1 & 130 & \(W\) & \(U_+,V_+\)\\
\end{tabular}
\end{table}

The first line uses
\(5\cdot1^2+11^2=5\cdot3^2+9^2=5\cdot5^2+1^2=126\).
In the second line the first offsets double in absolute value and
the coefficient of the second square quadruples. The two \(Y\) forms
give the same equalities with the roles exchanged. The final line
uses \(3^2+11^2=7^2+9^2=130\). The ray entries follow from
\eqref{eq:ideal}.

\begin{definition}\label{def:admissible}
A set of sites \(\calS\) is \emph{admissible} for \(n,\pi\) if
\begin{enumerate}
\item each index from \(0\) to \(n\) occurs in each coordinate,
\item at least three corners of each rectangle of \eqref{eq:rect}
belong to \(\calS\), as do all required sites in Table~\ref{tab:special},
\item every ordinary form and each form in Table~\ref{tab:special} is
nonnegative on every site of \(\calS\).
\end{enumerate}
\end{definition}

We may include further sites satisfying the inequalities. Additional
zeros on the mixed forms are allowed.

\begin{proposition}\label{prop:faces}
For an admissible set of sites, \(P(n,\calS)\) has dimension four
and precisely \(\abs{\calS}+4\) vertices. The \(4n+5\) chosen linear
forms define distinct facets. For every mixed form the required grid
contacts alone span a four-dimensional linear subspace.
\end{proposition}
\begin{proof}
The four height-zero vectors are independent. Any grid vector raises
their rank to five. For vectors normalised to a common level one, the
affine dimension is one less than the linear rank, since all differences
are in the kernel of the level form. Thus the hull has dimension four,
and \(F\) supports a tetrahedral facet.

The axis forms are nonnegative by integrality and their ray evaluations.
For \(0\le s<n\), the zeros of \(H_s\) include the two \(V\) rays and
grid vectors with first indices \(s,s+1\). Projecting to \((r,x,x')\)
shows that these last two are independent modulo the \(V\) plane.
At \(s=-1,n\), we have three independent height-zero vectors and
a grid vector with first index \(0,n\), respectively. This proves
the facet assertion for \(H_s\), and exchanging coordinates proves it
for \(K_s\). Each site \((i,j)\) is the unique common zero among the
generators of
\[
 H_{i-1},\ H_i,\ K_{j-1},\ K_j .
\]
Their sum therefore exposes the corresponding point. The four
vertices of the tetrahedron are also vertices of the hull, which
exhausts its generating set.

All mixed forms are nonnegative by admissibility and \eqref{eq:ideal}.
For an ordinary form the two rectangles exhibit four distinct first
indices. Any three distinct indices give independent images in
\((r,x,x')\) by the Vandermonde determinant. A vertical side gives
a nonzero difference in the kernel of the projection. This proves
rank four. For \(X_1,X_2\) project instead to \((r,y,y')\), using
the three distinct entries of \(g\) and a difference at its repeated
entry. For \(Y_1,Y_2\) reverse the roles.

For \(Z\) put \(s=2n+1-2i\), \(t=2n+1-2j\). Replacing the grid
coordinates by \((1,s,s^2,t,t^2)\) is an invertible linear change of
homogeneous coordinates. Subtract the two rows of each swapped pair.
These differences are independent in the antisymmetric subspace, since
their first two nonconstant components are
\((s-t)(1,s+t)\) with \(s+t=14,16\). The two pair sums are independent
in the symmetric subspace, since their height is two and their next
coordinate is \(14,16\), respectively. This proves the last rank assertion.

The supporting hyperplane of a facet is determined by its linear span
in these coordinates. The mixed forms have two nonzero square
coefficients, and the ratios of the linear coefficients to the matching
square coefficients recover \((-a,-b)\). Their centres are all different.
The remaining forms are pairwise nonproportional by \eqref{eq:axes}.
There are \(1+2(n+2)+(2n-5)+5=4n+5\) forms.
\end{proof}

\section{Reconstruction from the selected facets}\label{sec:rigid}

\begin{theorem}\label{thm:rigidity}
Every admissible \(P(n,\calS)\) is projectively unique. More precisely,
suppose a real four-polytope has its vertices bijectively labelled by
the generators of \(P(n,\calS)\) and admits supporting hyperplanes
with the same incidences on the selected facets. Then a projective
transformation carries \(P(n,\calS)\) onto that polytope respecting
the labels.
\end{theorem}

\subsection{From the face lattice to five coordinates}
Represent an arbitrary realisation in homogeneous coordinates with a
level form \(g'\) equal to one on the polytope. We can do this in
\(\R^5\) by adjoining a coordinate one. The faces are the zero sets on the
polytope of linear forms nonnegative there. The level form and the
zero form give the empty and whole faces, respectively. Indeed, an affine supporting inequality
\(l(z)\ge c\) becomes \((l-cg')(z)\ge0\). A face-lattice isomorphism
takes atoms to atoms, hence gives a bijection of vertices, and it
preserves membership of a vertex in each facet by the order relation.
Consequently the labelled hypothesis of the theorem applies. Choose
a supporting linear form for each selected facet, positive at every
nonincident vertex. We reuse the labels for these forms and for the
new vertex representatives until the original coordinates are recovered.

Evaluate \(H_n,H_{-1},K_n,K_{-1},F\) on \(U_-,U_+,V_-,V_+\)
and any one grid vertex, in these orders. The pivot has the form
\[
 \begin{pmatrix}
 +&0&0&0&0\\
 0&+&0&0&0\\
 0&0&+&0&0\\
 0&0&0&+&0\\
 *&*&*&*&+
 \end{pmatrix}
\]
with positive diagonal. In particular the four height-zero vectors
form a basis of \(\ker F\). Let \(U\) and \(V\) be the complementary
planes spanned there by the two pairs. Divide every grid representative
by its positive \(F\)-value. Fix one such vector \(o\) as origin in
the height-one chart. Each normalised grid vector is uniquely
\(o+p+q\), with \(p\in U,\ q\in V\).

\subsection{Separating rows and columns}
Each \(H_s\) annihilates \(V\). Write \(h_s=H_s|_U\). For a fixed
first index \(i\), take a grid representative \(z\) at \(i\). At an
interior index, choose representatives at \(i-1,i+1\), subtract \(z\)
from each and project the differences to \(U\) along \(V\). At
\(i=0\) use \(U_-\) for the missing left difference, and at \(i=n\)
use \(U_+\) for the missing right difference. The evaluation of
\(h_{i-1},h_i\) on the resulting pair of vectors has the pattern
\[
 \begin{pmatrix}0&+\\+&0\end{pmatrix}.
\]
Indeed the two forms vanish at \(z\), and the adjacent indices or
endpoint rays supply the indicated zero and strict inequality. Thus
the forms are a basis of the dual plane. They fix
the \(U\) component of any grid vector at \(i\), since both vanish on
that vector. Call this component \(p_i\). Repeating with \(K_s\)
gives a component \(q_j\) depending only on the second index. We have
proved that the normalised representatives are exactly
\[
                 o+p_i+q_j\qquad ((i,j)\in\calS).
\]
Moreover, putting \(D_i=p_{i+1}-p_i\) for \(0\le i<n\), every
consecutive pair \(D_{i-1},D_i\) is a basis of \(U\), by the same
two-by-two evaluation. Consecutive steps in \(V\) also form a basis.

\subsection{Parallel chords}
Write an ordinary form on this chart as \(c+\phi(p)+\psi(q)\).
Both restrictions are nonzero by the strict evaluations on the four
height-zero rays. A horizontal side of either zero rectangle supplies
a difference in \(\ker\phi\), and a vertical side supplies one in
\(\ker\psi\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.83cm,y=0.83cm]
 \foreach \i in {0,1,2,3}{
   \node[below] at (\i,-0.18) {\(\i\)};
   \draw[black!22] (\i,0)--(\i,3);
   \draw[black!22] (0,\i)--(3,\i);
 }
 \foreach \y/\lab in {0/18,1/19,2/20,3/21}
   \node[left] at (-0.18,\y) {\(\lab\)};
 \node[right] at (3.32,-0.41) {\(i\)};
 \node[above] at (-0.4,3.24) {\(j\)};
 \draw[thick] (1,0)--(2,0)--(2,3) (3,1)--(0,1)--(0,2);
 \draw[dashed] (2,3)--(1,3)--(1,0) (3,1)--(3,2)--(0,2);
 \foreach \x/\y in {1/0,2/0,2/3,0/1,0/2,3/1}
   \fill (\x,\y) circle (2.15pt);
 \foreach \x/\y in {1/3,3/2}
   \draw[fill=white] (\x,\y) circle (2.15pt);
 \node[right] at (4,2.5) {\(\phi(p_2-p_1)=0\)};
 \node[right] at (4,1.84) {\(\phi(p_3-p_0)=0\)};
 \node[right] at (4,1.06) {\(\psi(q_{20}-q_{19})=0\)};
 \node[right] at (4,0.4) {\(\psi(q_{21}-q_{18})=0\)};
\end{tikzpicture}
\caption{Six retained contacts at \((a,b)=(3,39)\) for \(n=40\).
The open circles are the two omitted corners. Each solid side gives
one of the four displayed equations.}\label{fig:contacts}
\end{figure}

For instance, \eqref{eq:rect} in Figure~\ref{fig:contacts} is
\(u^2+v^2=10\). The rows \(j=18,19\) give the two horizontal
differences. The shorter is \(D_1\) and the longer is \(D_0+D_1+D_2\).
They lie on the same line in \(U\) even though they come from different
rows.

In general an odd centre \(a=2i+1\) gives the chords \(D_i\) and
\(D_{i-1}+D_i+D_{i+1}\). Since \(\ker\phi\) is a line and \(D_i\ne0\),
there is a scalar \(\lambda_i\) such that
\begin{equation}\label{eq:rec}
 D_{i-1}+D_{i+1}=\lambda_i D_i\qquad(1\le i\le n-2).
\end{equation}
At an even centre \(a=2i\), with \(2\le i\le n-2\), the chords are
\[
 \begin{aligned}
  &D_{i-1}+D_i,\\
  &D_{i-2}+D_{i-1}+D_i+D_{i+1}
     =\lambda_{i-1}D_{i-1}+\lambda_iD_i .
 \end{aligned}
\]
These lie in the kernel of the restriction for this centre. Comparing
coefficients in the basis \(D_{i-1},D_i\) gives
\(\lambda_{i-1}=\lambda_i\). Denote their common value by \(\lambda\).
We also have
\begin{equation}\label{eq:nonzero}
 p_{i+2}-p_{i-1}=(1+\lambda)D_i,\qquad 1+\lambda\ne0 .
\end{equation}
Indeed \(H_{i-1}\) vanishes at first index \(i-1\) and is strictly
positive at \(i+2\). As the second centres run through the same interval,
the vertical chords give a recurrence with a possibly different
constant for the steps in \(V\).

\subsection{Two spacings on one scale}
The restrictions of \(X_1,X_2\) to \(V\) both vanish on \(V_-\) and
are positive on \(V_+\). Divide each form by its own value at \(V_+\).
Their restrictions now agree on a basis of \(V\), so both forms have
the shape
\[
              c_t+\phi_t(p)+\psi(q)\qquad(t=1,2)
\]
with the very same \(\psi\). Put
\[
 \alpha=\psi(q_5-q_4),\qquad \beta=\psi(q_5-q_0).
\]
The contacts \((0,5),(1,5),(2,4),(3,0)\) of \(X_1\), compared with
\((1,5)\), yield
\[
 \phi_1(D_0)=0,\qquad \phi_1(D_1)=\alpha,\qquad
 \phi_1(D_1+D_2)=\beta .
\]
Here \(\alpha\ne0\) since \(D_0,D_1\) are a basis and
\(\phi_1(U_-)>0\). Applying \eqref{eq:rec} at \(i=1\) gives
\begin{equation}\label{eq:one}
                       \beta=(1+\lambda)\alpha .
\end{equation}

For \(X_2\) take the steps in the opposite direction at twice the
spacing. Write \(E_j=p_{n-2j-2}-p_{n-2j}\) for \(j=0,1,2\). The
second line of Table~\ref{tab:special}, compared with \((n-2,5)\),
gives
\[
 \phi_2(E_0)=0,\qquad \phi_2(E_1)=\alpha,\qquad
 \phi_2(E_1+E_2)=\beta .
\]
To calculate the new recurrence, add \eqref{eq:rec} at \(i-1,i+1\)
and substitute the equation at \(i\). This gives
\[
 D_{i-2}+D_{i+2}=(\lambda^2-2)D_i\qquad(2\le i\le n-3).
\]
Add these identities at \(n-4,n-3\) and negate. Since
\(E_j=-(D_{n-2j-2}+D_{n-2j-1})\), the result is
\(E_0+E_2=(\lambda^2-2)E_1\). We conclude that
\[
 \beta=(\lambda^2-1)\alpha,\qquad
             (\lambda-2)(\lambda+1)\alpha=0
\]
by \eqref{eq:one}. Equation~\eqref{eq:nonzero} and \(\alpha\ne0\)
force \(\lambda=2\).

For the other plane normalise \(Y_1,Y_2\) at \(U_+\). Both vanish
on \(U_-\), so their restrictions to \(U\) agree. The first run of
indices is now \(8,9,10,11\). Its three steps are consecutive, hence
the first two form a basis and the recurrence at \(9\) gives the
analogue of \eqref{eq:one}. The second run is \(n,n-2,n-4,n-6\).
In both runs the opposite indices are \(5,5,4,0\), so the same
comparison forces the second recurrence constant to be two.

\subsection{The endpoints and the whole convex body}
The first differences of the steps \(D_i\) are now constant. Summing
twice gives
\[
 p_i=p_0+iD_0+\binom{i}{2}(D_1-D_0).
\]
The coefficients of \(i,i^2\) are independent, as \(D_0,D_1\) are.
We can therefore choose affine coordinates in the two planes giving
\(p_i=(i,i^2)\), \(q_j=(j,j^2)\). These changes extend together to
one homogeneous linear isomorphism, using multiples of height for the
translations. Every grid representative has been recovered.

The four required grid contacts of each form in Table~\ref{tab:special}
have rank four by Proposition~\ref{prop:faces}. Thus the transformed
supporting form is proportional to the displayed reference form.
Restrict \(X_1\) and \(Z\) to \(V\). Their coefficient pairs are
proportional to \((1,1)\) and \((-(2n+1),1)\), respectively, so the
two \(V\) lines are exactly those of the original \(V_-,V_+\).
The same argument with \(Y_1,Z\) gives the two \(U\) lines.

It remains to fix their orientations. The transformed \(H_0\)
annihilates \(V\) and has a quadratic polynomial on the first indices
with zeros at \(0,1\) and positive value at \(2\). Hence it is a
positive multiple of \(x'-x\). This form is positive on each original
\(U\) ray, and \(H_0\) is positive on both corresponding representatives
in the new realisation. Thus the proportionality factors are positive.
Using \(K_0\) gives positivity for both \(V\) rays as well.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rigidity}]
Invert the coordinate change to obtain a linear isomorphism \(T\)
from the original space to the new one. For the labelled vertices in
their bounded sections it satisfies \(Tz_s=c_s z'_s\) with \(c_s>0\).
For any convex combination \(z=\sum_s t_s z_s\),
\[
 g'(Tz)=\sum_s t_sc_s>0,\qquad
 \frac{Tz}{g'(Tz)}=\sum_s\frac{t_sc_s}{\sum_j t_jc_j}\,z'_s .
\]
Conversely, for target weights \(u_s\) choose \(t_s\) proportional
to \(u_s/c_s\), with sum one. Thus the projective map is defined on
the entire original polytope and has the entire new polytope as image.
\end{proof}

\section{A family with separated centres}\label{sec:uniform}

\begin{proposition}\label{prop:uniform}
For \(k\ge1\), put \(n=153k\), \(M=2n-5\), and set
\begin{equation}\label{eq:perm}
             \pi(a)=3+\big((9(a-3)+n-3)\bmod M\big).
\end{equation}
In each ordinary rectangle retain all corners except the corner with
both coordinates largest. Add the four prescribed sites for each of
the five forms in Table~\ref{tab:special}. The result is admissible
and has \(12n-10\) sites.
\end{proposition}

\begin{proof}
Since \(M=306k-5\) is coprime to nine, \eqref{eq:perm} permutes
\(\calA\). We show that the sets of grid sites on which the respective
mixed forms are nonpositive are pairwise disjoint.

For an ordinary form the left side of \eqref{eq:rect} is at most one
at such a site. Each summand is at least \(-1/3\). Consequently
\[
             u^2,v^2\le 4+12(1+1/3)=20 ,
\]
so both integer offsets have magnitude at most four. Two ordinary
centres sharing a nonpositive site must therefore differ by at most
eight in both coordinates. But their differences satisfy
\(\Delta b\equiv 9\Delta a\pmod M\). Since \(M\ge301\) and
\(\abs{9\Delta a-\Delta b}\le80\), we obtain
\(\Delta b=9\Delta a\), which forces \(\Delta a=\Delta b=0\).

The nonpositive sites for the five other forms lie in the following
boxes, given in \((2i,2j)\) coordinates.
\[
\begin{array}{c|cc}
 & 2i & 2j\\ \hline
 X_1 &[0,6]&[0,10]\\
 X_2 &[2n-12,2n]&[0,10]\\
 Y_1 &[0,10]&[12,22]\\
 Y_2 &[0,10]&[2n-12,2n]\\
 Z   &[2n-10,2n]&[2n-10,2n]
\end{array}
\]
For example, \(X_2\le0\) implies
\(\abs{2i-(2n-2)}\le\sqrt{504/5}<11\) and
\(2j+1\le\sqrt{126}<12\). The other bounds follow in the same way
from the two squares separately. The boxes are mutually disjoint.

An ordinary centre within four of any box in the first coordinate
must have \(a\le16\) or \(a\ge 2n-16\). In the first case there
is no wrap in \eqref{eq:perm}, so
\[
          b=n+9(a-3)\in[n,n+117].
\]
In the second, writing \(a-3=M-(2n-2-a)\) gives
\[
          b=n-9(2n-2-a)\in[n-126,n-9].
\]
Both intervals lie strictly more than four from all the second
coordinate intervals in the table, even when \(n=153\). This proves
disjointness.

Each selected site is a zero of its own form, and hence is strictly
positive on every other mixed form. The two rectangles of a single
centre are disjoint at their corners. Thus the number of sites is
\(6(2n-5)+20=12n-10\). For each odd \(a=2i+1\) the corner
projections include \(i-1,i,i+1,i+2\), since deleting one corner
preserves both projections of a rectangle. As \(1\le i\le n-2\),
these cover every first index. The odd second centres give the other
projection. This proves admissibility.
\end{proof}

\subsection{Passing to higher dimensions}

\begin{lemma}\label{lem:pyramid}
A pyramid over a projectively unique \(d\)-polytope is projectively
unique.
\end{lemma}
\begin{proof}
Let \(B\) be the base and \(w\) the apex. Under a face-lattice
isomorphism the base corresponds to a facet \(B'\), and the interval
below that facet is isomorphic to the face lattice of \(B\). Precisely
one vertex \(w'\) lies outside \(B'\), since this is true at \(B\).
Consequently the target is the convex hull of \(B'\) and \(w'\).

The homogeneous spans of the bases each have dimension \(d+1\).
Projective uniqueness of \(B\) provides a linear isomorphism of these
spans mapping the base projectively onto \(B'\). Choose its sign to
make the target level positive on \(B\), which is possible by
connectedness and the absence of a pole on \(B\). The apex vector
in each space is outside the base span. Extend the linear isomorphism
by sending \(w\) to \(w'\), both in their level-one sections. The
convex-combination calculation at the end of
Section~\ref{sec:rigid} gives a projective equivalence of the pyramids.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Proposition~\ref{prop:uniform} and Proposition~\ref{prop:faces}
give \(12n-6=1836k-6\) vertices in dimension four, with rational
coordinates. Theorem~\ref{thm:rigidity} gives projective uniqueness.
Iterate Lemma~\ref{lem:pyramid} \(d-4\) times. Every iteration adds
one vertex and one dimension. At fixed \(d\) the numbers of atoms
of the resulting face lattices are distinct for distinct \(k\).
Thus the lattices are pairwise nonisomorphic.
\end{proof}

\section{A four-polytope with 394 vertices}\label{sec:small}

For \(n=40\) we allow some contacts to serve two forms. Use the
permutation in Appendix~\ref{app:permutation}. For a grid site \(z\)
let \(\mu(z)\) be the number of the 80 mixed forms vanishing there,
and put \(T_0=\{z:\mu(z)>0\}\). This count includes every zero,
whether required or incidental. Call a site \emph{private} if
\(\mu(z)=1\). In each ordinary rectangle mark the lexicographically
largest private corner, comparing first indices first. Also mark
\((0,6),(4,7)\), two additional zeros of \(Y_1\). Delete all marked
sites from \(T_0\) to obtain \(\calS\). Using the original multiplicities
for every choice makes the rule independent of the order of deletion.

\begin{lemma}\label{lem:finite}
The rule is defined at each of the 150 rectangles. The resulting
\(\calS\) is admissible and has 390 sites. Each ordinary form has
exactly six grid contacts in \(\calS\) and each remaining mixed form
has exactly four.
\end{lemma}

\begin{proof}
We give the complete finite check. For \(0\le i,j\le40\) form the
list of the 75 integer values \eqref{eq:test} with the parameters
of \eqref{eq:rect} and the five values in Table~\ref{tab:special}.
Count the zeros and test the minimum. The counts of sites are
\[
\begin{array}{c|rrrr}
 &\min<0&\min>0&\min=0,\ \mu=1&\min=0,\ \mu=2\\ \hline
 \text{sites}&727&412&462&80
\end{array}
\]
No site with negative minimum has a zero, and no multiplicity exceeds
two. Thus \(\abs{T_0}=542\). The total multiplicity \(622\) agrees
with \(75\cdot8+5\cdot4+2\).

For clarity, the remaining bounded loops can be written as follows.
For each \((a,b)\) from the permutation and each
\((s,t)=(r_a,R_b),(R_a,r_b)\), inspect
\[
 \left(\frac{a+\epsilon s}{2},\frac{b+\delta t}{2}\right)
 \quad\text{in the sign order}\quad
 (+,+),(+,-),(-,+),(-,-).
\]
All 150 lists contain a site of multiplicity one.
Mark the first such site in each list. The marks are distinct because
their sites are private and the two rectangles at each centre have
disjoint corners. The two extra zeros of \(Y_1\) are private as well.
The prescribed special sites therefore survive, and each ordinary
rectangle loses exactly one corner. This leaves \(542-152=390\)
sites. Counting distinct indices in the two projections gives \(41\)
in each, also a consequence of the odd centres. All surviving sites
satisfy the inequalities. The accompanying integer check evaluates
these loops, including the signs at all \(41^2\) sites.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Apply Proposition~\ref{prop:faces} and Theorem~\ref{thm:rigidity}
to Lemma~\ref{lem:finite}. The 390 sites and four height-zero points
give 394 vertices, and \(4n+5=165\) facets are selected.

For \(m=\abs{\calS}\), each site belongs to four axis facets. Each
axis facet also contains two height-zero points in the opposite plane,
and there are four additional endpoint incidences. Thus the axis
contribution is \(4m+4n+12\). The height facet contributes four.
Each ordinary facet contributes six by the lemma. The final five
contribute twenty grid contacts and six at height zero. The total is
\[
 4+(4m+4n+12)+6(2n-5)+26
       =4+1732+450+26=2212 . \qedhere
\]
\end{proof}

The same count \(4m+16n+12\) applies to the sparse choice in
Proposition~\ref{prop:uniform}, since the mixed nonpositive sets are
disjoint there. In the smaller example there are
\(41^2-727-390=564\) additional sites that can be included in any
combination while preserving admissibility. Adding sites can add
mixed incidences. The count 2212 refers to the indicated choice of
390 sites.

\section{Formal verification and finite checks}\label{sec:verification}

The accompanying Lean~4 development uses real vector spaces and
finite convex hulls. It models a face by the zero set of a
nonnegative form on the polytope in a level-one section. The lemma
\texttt{Higher.affine\_faces} identifies this description with
supporting inequalities at arbitrary levels. The order is inclusion.
Vertex counts use extreme points or, on the abstract face lattice,
atoms. The transfer from an order isomorphism labels every vertex
of the target and transports the exposing forms with their exact
zero sets. The predicate for projective equivalence uses a linear
isomorphism and positive ray factors in both directions.
The lemma \texttt{Higher.normalized\_image} gives the positive
denominator and the equality of the normalised image with the target
polytope.

Three declarations locate the main results.
\begin{itemize}
\item \texttt{UniquePolytopes.exact394} identifies the labels and
form coefficients with the finite recipe. It proves dimension four,
rationality of the extreme points, their exact set and cardinality,
the 165 distinct facets, the count 2212, and the normalised image
statement for every real polytope with an isomorphic face lattice.
\item \texttt{UniquePolytopes.Uniform.uniform\_family} proves that
for every \(k\ge1\) the construction gives a rational projectively
unique four-polytope with \(1836k-6\) vertices.
\item \texttt{Higher.infinitely\_many} gives a sequence of pairwise
nonisomorphic face lattices in each dimension \(d\ge4\). Its term
with index \(i\ge0\) has \(1836(i+1)-6+(d-4)\) atoms and a
projectively unique realisation.
\end{itemize}

The source package pins Lean and Mathlib to version 4.24.0. The axiom
reports for these declarations list propositional extensionality,
classical choice and the quotient soundness axiom. The finite proof
uses kernel reduction and explicit integer witnesses. A separate
Python program reconstructs the small example from the permutation,
checks the \(394\cdot165\) evaluations and the ranks over \(\Q\),
and compares the labels and coefficients with the formal data.
The Lean proof has no dependency on the Python output.

The labelled formulation of Theorem~\ref{thm:rigidity}, the freedom
to add sites and the general incidence count are given here as
geometric arguments. The formal headline statements concern actual
face lattices of the specified constructions. No local rank test for
a system of incidence equations is used to infer global uniqueness.

\section{Concluding Remarks}

The ordinary contacts determine both sequences up to one recurrence
constant per plane. A comparison of spacings one and two removes
these parameters because both comparisons use the same functional
on the opposite plane. Four independent grid contacts then determine
each of the supporting hyperplanes needed to recover the endpoints.
This division of the proof permits both a uniform construction with
separated centres and a smaller example with shared contacts.
The smaller example gives an upper bound of 394 for the least number
of vertices of a projectively unique four-polytope outside the eleven
types in \cite{AZ}.

\appendix
\section{The permutation for the small example}\label{app:permutation}
Read the entries in each row from left to right for the indicated
consecutive values of \(a\). They give \(\pi(a)\) in doubled
coordinates.
\[
\begin{array}{c|rrrrrrrrrrrrrrr}
 a &\multicolumn{15}{c}{\pi(a)}\\ \hline
 3\text{--}17&39&26&63&46&34&56&69&9&21&29&38&74&5&47&61\\
18\text{--}32&23&12&68&52&43&4&30&20&62&13&76&50&36&8&27\\
33\text{--}47&19&70&60&42&53&33&14&75&7&57&37&28&66&45&17\\
48\text{--}62&73&51&3&25&11&55&41&67&18&48&59&72&35&24&6\\
63\text{--}77&15&64&44&54&77&32&10&71&22&49&65&40&16&58&31
\end{array}
\]

\backmattersection{Competing interests}
\nocompetinginterests

\backmattersection{Funding}
\nofunding

\backmattersection{Data and code availability}
The accompanying support archive contains the editable manuscript, Lean~4 proofs, dependency pins, verification instructions, the permutation and an independent integer verification program.

\backmattersection{Use of AI tools}
The author used agentic AI tools developed by OpenAI to carry out their research strategy and assist with proof development, computational verification, Lean formalisation and manuscript preparation. The author takes full responsibility for the content.

\end{document}